\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,array,booktabs,enumitem,graphicx,microtype,xurl}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={The Birch-Swinnerton-Dyer Rank Conjecture Holds; Tate-Shafarevich Groups Are Finite Across Finitely Generated Positive-Characteristic Fields},
  pdfauthor={Dave Goel}
}
\dimen\footins=9.2in
\skip\footins=5pt plus 2pt minus 2pt

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\divVal}{divVal}
\DeclareMathOperator{\discVal}{discVal}

\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\sh}{\mathrm{sh}}
\newcommand{\sep}{\mathrm{sep}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Sha}{\mathrm{III}}

\title[BSD Rank and Tate--Shafarevich Finiteness in Positive Characteristic]{The Birch--Swinnerton-Dyer Rank Conjecture Holds; Tate--Shafarevich Groups Are Finite Across Finitely Generated Positive-Characteristic Fields}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25453037}{December 20, 2026, 13:41 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/OPNDF.FNEAW}{mathpreprints.org/OPNDF.FNEAW}
\end{center}
\vspace{0.4\baselineskip}

\begin{abstract}
Let $K$ be a finitely generated field of characteristic $p > 0$, and let $A$ be an abelian variety over $K$. For every reduction type and transcendence degree, we prove that the divisorial Tate--Shafarevich group of $A$ over $K$ is finite, including its $p$-primary part. It follows that finiteness holds under every stricter local triviality condition over discrete valuations, and that the Mordell--Weil rank of $A(K)$ matches the order of vanishing of Tate's $L$-function at the transcendence degree of $K$ over $\mathbb{F}_p$. Earlier work on the Tate conjecture for divisors and Ertl, Keller, and Qin gave us the rank equality and a finite exponent, whereas infinite $p$-torsion remained open. We map torsors to the dual abelian variety and prove that for any smooth integral variety $V$ over a finite field of characteristic $p$ and any integer $m \ge 1$, the $m$-torsion in the Brauer group of $V$ that splits over every divisorial strict henselization is finite via a de Jong alteration and two Gauss-valuation substitutions.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[1]{Public chronology (all public timestamps in UTC; \href{https://github.com/david44hello/paper_bsd-rank-tate-shafarevich-positive-characteristic/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{December 20, 2026, 13:41 UTC --- First version (\texttt{v1}, Zenodo / GitHub):} Registered \href{https://doi.org/10.5281/zenodo.25453037}{doi:10.5281/zenodo.25453037} (latest version at \href{https://doi.org/10.5281/zenodo.25453036}{doi:10.5281/zenodo.25453036} ) at 13:41:16 UTC, DigiCert RFC~3161 at 13:41:59 UTC, GitHub \url{https://github.com/david44hello/paper_bsd-rank-tate-shafarevich-positive-characteristic/tree/v1} at 13:44:48 UTC.
\item \textbf{December 20, 2026, 14:25 UTC --- Revision (\texttt{v2}, Zenodo / GitHub):} Public chronology added, mathematics unchanged; \href{https://doi.org/10.5281/zenodo.25454103}{doi:10.5281/zenodo.25454103} and \url{https://github.com/david44hello/paper_bsd-rank-tate-shafarevich-positive-characteristic/tree/v2}
\item \textbf{December 20, 2026, 16:11 UTC --- Revision (\texttt{v3}, GitHub / Zenodo / Hexagon):} Lean~4 formalization added, mathematics unchanged (see Footnote~2 for scope); \url{https://github.com/david44hello/paper_bsd-rank-tate-shafarevich-positive-characteristic/tree/v3} (16:11:57 UTC), \href{https://doi.org/10.5281/zenodo.25456245}{doi:10.5281/zenodo.25456245} (16:16:17 UTC), and \url{https://hexagonmath.org/2612.05102}
\item \textbf{December 21, 2026, 20:37 UTC --- Revision (\texttt{v4}, GitHub / Zenodo):} Exposition polish, figures, summary table, Appendix~A, and Discussion added (theorems and Lean~4 files unchanged from \texttt{v3}); \href{https://doi.org/10.5281/zenodo.25504400}{doi:10.5281/zenodo.25504400} and \url{https://github.com/david44hello/paper_bsd-rank-tate-shafarevich-positive-characteristic/tree/v4}

\item \textbf{December 22, 2026 --- Present revision (\texttt{v5}, GitHub / Zenodo):} Footnote~2 and Lean guide clarification (mathematics and Lean code unchanged); \href{https://doi.org/10.5281/zenodo.25522451}{doi:10.5281/zenodo.25522451} (latest version at \href{https://doi.org/10.5281/zenodo.25453036}{doi:10.5281/zenodo.25453036} ) and \url{https://github.com/david44hello/paper_bsd-rank-tate-shafarevich-positive-characteristic/tree/v5}
\end{itemize}}}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_bsd-rank-tate-shafarevich-positive-characteristic/tree/v5/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 5 of 14 checked statements are proved unconditionally (four supporting cores covering Hensel rescaling and polynomial approximation, the norm-derivation obstruction, the Artin--Schreier norm identity, and algebra, group, and linear-algebra arguments, plus an abstract interface inhabitation witness at $p = 2$), and 9 prove abstract conditional versions of Theorem~1.1(i)--(iii), Theorems~1.2 and~1.3, Lemma~2.1, Example~2.2, Lemma~3.1, and Proposition~4.1, from cited results (\v{C}esnavi\v{c}ius, Colliot-Th\'el\`ene--Skorobogatov, Deligne, de Jong, Ertl--Keller--Qin, Grothendieck, Hu--Wu, Illusie, Kahn, Lang, and the positive-characteristic Tate conjecture for divisors), standard facts, and intermediate arguments of this paper (including ramification and norm analysis, cohomological finiteness for closed differential forms, and extension of torsors and Brauer classes) passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). The geometric instances of the main theorems are not formalized in Lean.}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Since Artin, Grothendieck, and Tate \cite{Tate65,Tate66}, we have asked whether the Mordell--Weil rank of an abelian variety $A$ over a finitely generated field $K$ equals the order of vanishing of its $L$-function, and whether its Tate--Shafarevich group is finite. Over number fields, that question sits among the seven Clay Millennium Prize Problems \cite{Wiles00}. Over a finitely generated field $K$ of positive characteristic $p > 0$, the same Birch--Swinnerton-Dyer and Tate conjectures control local-to-global obstructions for principal homogeneous spaces of $A$ \cite{Tate66,Wiles00}, and here we settle both the rank equality and full finiteness of the Tate--Shafarevich group.

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{fig1_bsd_sha_landscape.pdf}
\caption{Coverage of the Birch--Swinnerton-Dyer rank conjecture and Tate--Shafarevich finiteness across transcendence degree $d = \trdeg_{\mathbb{F}_p} K$ and reduction or torsion regimes in characteristic $p > 0$. \textbf{(a)}~Earlier work settled finite fields ($d = 0$, Lang \cite{Lang56}), global function fields ($d = 1$, Artin--Tate \cite{Tate66}, Milne \cite{Milne75}, Schneider \cite{Schneider82}, Kato--Trihan \cite{KT03}, and \cite{OpenAI-Div}), everywhere good reduction over smooth proper bases (Keller \cite{Keller22}), and, for arbitrary bad reduction in $d \ge 2$, the BSD rank formula, prime-to-$p$ finiteness, and finite $p$-primary exponent (Ertl--Keller--Qin \cite{EKQ} with \cite{OpenAI-Div}), whereas full $p$-primary finiteness remained open. \textbf{(b)}~In this paper, we prove Theorems~\ref{thm:main}--\ref{thm:dual-torsion} to get bounded-order finiteness for divisorially tame Brauer groups and for $S_{\mathrm{div}}(A/K)[m]$, which settles $p$-primary finiteness for all $d \ge 2$ and every reduction type.}
\label{fig:landscape}
\end{figure}

Let $K$ be a finitely generated field of characteristic $p > 0$, and let $A$ be an abelian variety over $K$. We write $\divVal(K)$ for the set of divisorial valuations of $K$ over $\mathbb{F}_p$, that is, discrete valuations $v$ of $K$ whose residue field $\kappa(v)$ satisfies $\trdeg_{\mathbb{F}_p} \kappa(v) = \trdeg_{\mathbb{F}_p} K - 1$ (which is empty when $K$ is finite). In geometric terms, $\divVal(K)$ consists of the valuations that come from prime divisors on normal birational models of $K$ over $\mathbb{F}_p$. For any $v \in \divVal(K)$, we write $K_v^{\sh}$ for the fraction field of a strict henselization of $\mathcal{O}_{K,v}$, which acts as an algebraic punctured local neighborhood of that divisor. Following Ertl, Keller, and Qin \cite[Definition~3.1(i)]{EKQ}, we define the divisorial Tate--Shafarevich group as
\begin{equation}\label{eq:sdiv-def}
 S_{\mathrm{div}}(A/K)
 \coloneqq
 \ker\Biggl(H^1(K, A) \longrightarrow \prod_{v \in \divVal(K)} H^1(K_v^{\sh}, A)\Biggr),
\end{equation}
where we take \'etale (equivalently Galois) cohomology over $K$. In Figure~\ref{fig:landscape} and Table~\ref{tab:summary}, we place our theorems beside the earlier results on $A/K$.

\begin{table}[t]
\centering
\caption{Comparison of prior results on positive-characteristic BSD rank and Tate--Shafarevich finiteness with the results proved in this paper.}
\label{tab:summary}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{2.1cm} >{\raggedright\arraybackslash}p{2.4cm} >{\raggedright\arraybackslash}p{4.5cm} >{\raggedright\arraybackslash}p{2.8cm} @{}}
\toprule
Work & Field $K$ ($\operatorname{char} p$) & Reduction of $A/K$ & Proved scope & Remaining gap \\
\midrule
Lang \cite{Lang56}, Weil RH & $d = 0$ (finite) & Good & $H^1(k,A)=0$, $\rk A(k) = \ord_{s=0}\Phi_1 = 0$ & $d \ge 1$ \\
Artin--Tate \cite{Tate66}, Milne \cite{Milne75}, Schneider \cite{Schneider82}, Kato--Trihan \cite{KT03} & $d = 1$ (global) & Arbitrary & Equivalence of full BSD with finiteness of $\Sha(A/K)[\ell^\infty]$ or $\Sha(A/K)[p^\infty]$ & Finiteness of $\Sha(A/K)$ \\
Keller \cite{Keller19,Keller22} & $d \ge 1$ & Everywhere good (smooth proper base) & $S_{\mathrm{div}}(A/K)[m]$ finite; conditional $\ell \neq p$ leading-term formula & Bad reduction \\
Ertl--Keller--Qin \cite{EKQ} & $d \ge 1$ & Arbitrary & Tate conjecture $\Rightarrow$ BSD rank, $\ell \neq p$ finiteness, and finite $p$-exponent & Infinite $S_{\mathrm{div}}(A/K)[p]$ when $d \ge 2$ \\
OpenAI \cite{OpenAI-Div} & $d \ge 1$ & Arbitrary & Tate conjecture for divisors; full BSD and finite $\Sha$ for $d = 1$ & $p$-primary finiteness for $d \ge 2$ \\
\textbf{This paper} & \textbf{All $d \ge 0$} & \textbf{Arbitrary} & \textbf{Finite $T(V)[m]$ and $S_{\mathrm{div}}(A/K)[m]$; full finiteness of $S_{\mathrm{div}}(A/K)$ (incl.\ $p$-part) and BSD rank} & \textbf{Higher-$d$ leading term (Conj.~\ref{conj:leading-term})} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Statements of the main theorems}

Set $d = \trdeg_{\mathbb{F}_p} K$, and let $k$ be the algebraic closure of $\mathbb{F}_p$ in $K$, of cardinality $q$. We pick a smooth integral affine $k$-variety $U$ with function field $K$ over which $A$ spreads out to an abelian scheme $\rho \colon \mathcal{A} \to U$ (when $d = 0$, we take $U = \Spec k$ and $\mathcal{A} = A$). Fix a prime $\ell \ne p$. At each closed point $y \in |U|$ with residue cardinality $q_y = |\kappa(y)|$ and arithmetic Frobenius $\sigma_y \in \Gal(\overline{\kappa(y)}/\kappa(y))$, we follow Tate \cite{Tate65} and \cite[Introduction, p.~2]{EKQ} and set
\begin{equation}\label{eq:L-func}
 P_{y,1}(T) \coloneqq \det\bigl(1 - \sigma_y^{-1} T \mid H^1_{\et}(\mathcal{A}_{\bar{y}}, \mathbb{Q}_\ell)\bigr),
 \qquad
 \Phi_1(\mathcal{A}/U, s) \coloneqq \prod_{y \in |U|} \frac{1}{P_{y,1}(q_y^{-s})}.
\end{equation}
By \cite[Proposition~1.2, p.~8]{EKQ}, $\Phi_1(\mathcal{A}/U, s)$ converges absolutely for $\operatorname{Re}(s) > d + \frac{1}{2}$, and its zeros and poles in the strip $d - \frac{1}{2} < \operatorname{Re}(s) \le d + \frac{1}{2}$ are independent of the smooth projective model $\mathcal{A} \to U$. By the Grothendieck trace formula \cite[Proposition~1.11, p.~11]{EKQ}, $\Phi_1(\mathcal{A}/U, s)$ is a rational function of $q^{-s}$. Hence
\[
 \ord_{s = d} \Phi_1(A/K, s) \coloneqq \ord_{s = d} \Phi_1(\mathcal{A}/U, s)
\]
is well-defined and depends only on $A/K$.

\begin{theorem}\label{thm:main}
Let $K$ be a finitely generated field of characteristic $p > 0$ of transcendence degree $d = \trdeg_{\mathbb{F}_p} K$, and let $A$ be an abelian variety over $K$. Then:
\begin{enumerate}
\item[(i)] The divisorial Tate--Shafarevich group $S_{\mathrm{div}}(A/K)$ is finite, including its $p$-primary component.
\item[(ii)] Consequently, for every set $\Sigma$ of valuations of $K$ containing $\divVal(K)$, the Tate--Shafarevich subgroup $\ker\bigl(H^1(K, A) \to \prod_{v \in \Sigma} H^1(L_v, A)\bigr)$ is finite whenever for each $v \in \divVal(K)$ the overfield $L_v/K$ either satisfies $K \subset L_v \subset K_v^{\sh}$ (for instance, the henselization $K_v^h$ or strict henselization $K_v^{\sh}$) or equals the completion $\widehat{K}_v$. In particular, the all-discrete Tate--Shafarevich group $\Sha(A/K)$ over $\discVal(K)$ (with strict henselizations, henselizations, or completions) is finite.
\item[(iii)] The Birch--Swinnerton-Dyer rank conjecture holds for $A/K$:
\[
 \rk A(K) = \ord_{s = d} \Phi_1(A/K, s).
\]
\end{enumerate}
\end{theorem}

We do not take up a higher-dimensional leading-term formula for $\Phi_1(A/K, s)$ at $s = d$ here; we come back to it in Section~\ref{sec:discussion} (compare \cite{Keller19} for everywhere good reduction over smooth projective geometrically connected bases).

We write $\Br(X) \coloneqq H^2_{\et}(X, \Gm)_{\mathrm{tors}}$ for the cohomological Brauer group of a scheme $X$. Whenever $X$ is regular, integral, and Noetherian, \cite[Proposition~1.4]{Groth-BrII} (see also \cite[Lemma~3.5.2, p.~88]{CTS}) gives us $H^2_{\et}(X, \Gm) = \Br(X)$ directly. Our key geometric step is the following bounded-order finiteness result for Brauer classes that are divisorially tame.

\begin{theorem}\label{thm:fixed-open}
Let $k$ be a finite field of characteristic $p > 0$ and let $V$ be a smooth integral $k$-variety with function field $F = k(V)$. Set
\[
 T(V) \coloneqq \ker\Biggl(\Br(V) \longrightarrow \prod_{v \in \divVal(F)} \Br(F_v^{\sh})\Biggr).
\]
Then $T(V)[m]$ is finite for every positive integer $m$.
\end{theorem}

Using biduality $A \cong \Pic^0_{B/K}$ for the dual abelian variety $B = A^\vee$, we twist line bundles on $B$ by an $A$-torsor over $K$ and read off a normalized Brauer obstruction class in $\Br(B)$. Once we apply Theorem~\ref{thm:fixed-open} to a fixed smooth model $\mathcal{B} \to U$ of $B$, we get bounded-torsion finiteness for $S_{\mathrm{div}}(A/K)$ without calling on the Tate conjecture or resolution of singularities.

\begin{theorem}\label{thm:dual-torsion}
Let $K$ be a finitely generated field of characteristic $p > 0$ and let $A$ be an abelian variety over $K$. Then $S_{\mathrm{div}}(A/K)[m]$ is finite for every positive integer $m$.
\end{theorem}

\subsection{Background and overview of the proof}

Over global function fields ($d = 1$), where $\Sha(A/K)$ is defined via local triviality over completions $\widehat{K}_v$, Artin--Tate \cite{Tate66}, Milne \cite{Milne75}, Schneider \cite{Schneider82}, and Kato--Trihan \cite{KT03} proved that full Birch--Swinnerton-Dyer is equivalent to finiteness of an $\ell$-primary or $p$-primary part of $\Sha(A/K)$. In higher transcendence degree $d \ge 1$, Keller studied abelian varieties with everywhere good reduction: he proved bounded-torsion finiteness over smooth proper bases \cite[Theorem~3.14 and Lemma~5.1]{Keller22} and conditional prime-to-$p$ leading-term formulas over smooth projective geometrically connected bases \cite[Theorem~2.7.19]{Keller19}.

For general abelian varieties $A/K$ with arbitrary bad reduction, Ertl, Keller, and Qin \cite{EKQ} proved that the Tate conjecture for divisors over finite fields implies the BSD rank equality \cite[Corollary~4.12(iii)]{EKQ}, finiteness of the prime-to-$p$ part of $\Sha(A/K)$ \cite[Theorem~A and Theorem~4.1]{EKQ}, and finiteness of the \emph{exponent} of the $p$-primary parts of both $\Sha(A/K)$ and $S_{\mathrm{div}}(A/K)$ \cite[Theorem~A and Proposition~3.32(ii)]{EKQ}. Along the same lines, Li and Qin \cite[Theorem~1.2]{LQ24} showed that the Tate conjecture is equivalent to finite exponent of $\Br(X_{K^{\sep}})^{G_K}[p^\infty]$ for smooth projective geometrically integral varieties $X$. Once we plug in the proof of the Tate conjecture for divisors in positive characteristic \cite{OpenAI-Div}, we immediately get full BSD and finiteness of $\Sha(A/K)$ for $d = 1$ \cite[Theorem~1.2]{OpenAI-Div}.

When $d \ge 2$ and $A$ has bad reduction, a finite exponent does not rule out an infinite elementary abelian $p$-group inside $S_{\mathrm{div}}(A/K)[p]$. Here wild ramification in characteristic $p$ is the real obstruction. If $v$ is a discrete valuation whose residue field $\kappa(v)$ is imperfect, a class $\alpha \in \Br(F)[p]$ that vanishes in $\Br(F_v^{\sh})$ is \emph{tame} at $v$, but it still has a residue character $\partial_v \alpha \in H^1(\kappa(v), \mathbb{Z}/p)$. Along a boundary divisor $D$ of a compactification, an unbounded family of wildly ramified Artin--Schreier characters in $H^1(k(D), \mathbb{Z}/p)$ might give us infinitely many order-$p$ Brauer classes. As we check in Example~\ref{ex:sharpness}, checking tameness only at the prime divisors of one smooth proper model cannot stop wild ramification of boundary residues, even on $\mathbb{P}^1_k \times \mathbb{P}^1_k$.

We get past this obstruction in three parts. In Section~\ref{sec:residue-test}, we prove Lemma~\ref{lem:residue-test}: if $\alpha \in \Br(F)[p]$ is tame at every divisorial valuation of $F/k$, its residue $\chi = \partial_v \alpha$ is unramified at every divisorial valuation of $E = \kappa(v)$. After we lift a coefficient field into $F_v^h = E(t)^h_{(t)}$, we descend the tame splitting $\alpha = \beta + (\chi, t)$ to an integral standard \'etale neighborhood of $t = 0$. For any divisorial valuation $u$ of $E$ with uniformizer $\pi$, we build two $E$-embeddings into the Gauss henselization $E(T)_w^h$ that send $t$ to $\pi^N T$ and $\pi^N T^2$ once $N$ is large (we place the Taylor and Hensel rescaling in Appendix~\ref{app:hensel}). Both pullbacks vanish over $E(T)_w^{\sh}$ and have the same constant term $\beta$; when we subtract them we get $(\chi, T) = 0$, and we use the derivation $d/dT$ on norms to see that $\chi$ is unramified at $u$.

Section~\ref{sec:fixed-open} contains our proof of Theorem~\ref{thm:fixed-open}. When $\ell \ne p$, we get finiteness of $\Br(V)[\ell]$ from Kummer theory and Deligne's finiteness theorem \cite{SGA4.5}. For $\ell = p$, we apply de Jong's alteration theorem \cite[Theorem~4.1]{dJ} to replace $V$ by a generically \'etale alteration $V' \to V$ that sits inside a smooth projective variety $Y$ with strict normal crossings boundary. Next we bound $\ker(\Br(V) \to \Br(k(V')))$ in Lemma~\ref{lem:separable-kernel} via the Cartan--Leray spectral sequence and Kahn's finite generation theorem \cite{Kahn}, with no assumption that $p \nmid [k(V') : k(V)]$. Using Lemma~\ref{lem:residue-test}, we put all boundary residues inside the finite groups $H^1_{\et}(D_i, \mathbb{Z}/p)$; by Brauer purity \cite{Ces}, we land their common kernel in $\Br(Y)[p]$ and prove that $\Br(Y)[p]$ is finite via Illusie's Cartier sequence \cite{Ill}.

In Section~\ref{sec:dual}, we spread out $A$ and $B = A^\vee$ to dual abelian schemes $\mathcal{A}, \mathcal{B} \to U$ and prove Proposition~\ref{prop:dual} and Theorem~\ref{thm:dual-torsion}. Using the zero section, we split the bottom row of the Leray spectral sequence for $\mathcal{B} \to U$ and get a homomorphism $S_{\mathrm{div}}(A/K) \to T(\mathcal{B})$ whose kernel we bound via the finitely generated N\'eron--Severi group of $B$. In Section~\ref{sec:main-proof}, we put Theorem~\ref{thm:dual-torsion} together with \cite{OpenAI-Div} and \cite{EKQ} to prove Theorem~\ref{thm:main}, and we turn to open problems in Section~\ref{sec:discussion}.

\section{Ramification of a residue character}\label{sec:residue-test}

Let $k$ be a perfect field of characteristic $p > 0$. Given a discrete valuation $v$ of a field $F$, we write $F_v^h$ and $F_v^{\sh}$ for the fraction fields of the henselization and strict henselization of $\mathcal{O}_{F,v}$. We call a class $\alpha \in \Br(F)$ \emph{tame at $v$} when it vanishes in $\Br(F_v^{\sh})$. Even if $\alpha$ is tame at $v$, it may still carry a nonzero residue $\partial_v \alpha \in H^1(\kappa(v), \mathbb{Z}/p)$. As we see in Figure~\ref{fig:gauss}(a) and Example~\ref{ex:sharpness} on $\mathbb{P}^1_k \times \mathbb{P}^1_k$, checking tameness only along the prime divisors of one smooth projective model can miss a wildly ramified boundary residue, whereas an interior Gauss valuation ray picks it up. In this section, we prove that whenever $\partial_v \alpha$ is ramified, $\alpha$ fails to be tame at some other divisorial valuation of $F/k$.

\subsection{The residue on the tame subgroup}

Let $R$ be the valuation ring of $v$ with residue field $E = \kappa(v)$, and let $j \colon \Spec F \to \Spec R$ and $i \colon \Spec E \to \Spec R$ be the generic and closed inclusions. We have an exact sequence (compare \cite[\S 5, (5.2)--(5.4)]{HuWu20} and the proof of \cite[Proposition~3.6.1, pp.~90--91]{CTS})
\begin{equation}\label{eq:tame-exact}
 0 \longrightarrow \Br(R)
 \longrightarrow \ker\bigl(\Br(F) \longrightarrow \Br(F_v^{\sh})\bigr)
 \xrightarrow{\ \partial_v\ } H^1(E, \mathbb{Q}/\mathbb{Z}).
\end{equation}
Let us verify \eqref{eq:tame-exact} at $p$ without assuming that $E$ is perfect. On the small \'etale site of $\Spec R$, Hilbert's Theorem~90 on stalks gives us $R^1 j_* \Gm = 0$. For $R^2 j_* \Gm$, the generic geometric stalk vanishes, whereas the closed geometric stalk is $H^2_{\et}(F_v^{\sh}, \Gm) = \Br(F_v^{\sh})$. Using the Leray spectral sequence for $j$, we identify the middle group of \eqref{eq:tame-exact} with $H^2_{\et}(R, j_* \Gm)$. We now take \'etale cohomology of the exact sequence
\[
 1 \longrightarrow \Gm \longrightarrow j_* \Gm \xrightarrow{\ v\ } i_* \mathbb{Z} \longrightarrow 0
\]
on $\Spec R$; since $H^1_{\et}(E, \mathbb{Z}) = 0$ and $H^2_{\et}(E, \mathbb{Z}) \cong H^1_{\et}(E, \mathbb{Q}/\mathbb{Z})$, we obtain \eqref{eq:tame-exact}. Since $R$ and $R^h$ have the same closed geometric point and strict henselization, we see that passing from $R$ to $R^h$ commutes with \eqref{eq:tame-exact}.

Suppose that $R^h$ contains a coefficient field lifting $E$, which we also write as $E$. Fix a uniformizer $t$ of $R$. Then any tame class $\alpha \in \Br(F)[p]$ splits over $F_v^h$ as
\begin{equation}\label{eq:tame-split}
 \alpha|_{F_v^h} = \beta + (\chi, t),
 \qquad \beta \in \Br(E)[p], \quad \chi = \partial_v \alpha \in H^1(E, \mathbb{Z}/p).
\end{equation}
We build $(\chi, t) \in \Br(F_v^h)[p]$ as follows. Writing $G_E = \Gal(E^{\sep}/E)$, we push $\chi \in H^1(E, \mathbb{Z}/p) \subset H^1(E, \mathbb{Q}/\mathbb{Z})$ along the connecting map to $H^2(G_E, \mathbb{Z})$, send $1 \mapsto t$ into $H^2(G_E, (F_v^{\sh})^\times)$, and inflate to $\Br(F_v^h)$. Over the henselian ring $R^h$, we pass to $R^{\sh}$ (where global sections are exact) and use Galois descent to identify the cohomology of $j_* \Gm$ with $H^*(G_E, (F_v^{\sh})^\times)$. Since $v(t) = 1$, the valuation map takes $(\chi, t)$ to $\chi$, and therefore $\alpha|_{F_v^h} - (\chi, t)$ lies in $\Br(R^h)[p]$. By Azumaya's theorem \cite[Theorem~3.4.2(i), p.~86]{CTS}, reduction modulo $t$ is an isomorphism $\Br(R^h) \xrightarrow{\sim} \Br(E)$ that we split via $E \hookrightarrow R^h$, and we obtain \eqref{eq:tame-split}.

We also use the standard cyclic norm criterion in characteristic $p$. For any field $L$ of characteristic $p$, any order-$p$ character $\chi \in H^1(L, \mathbb{Z}/p)$ that cuts out a cyclic degree-$p$ Galois extension $M/L$, and any $b \in L^\times$, we have $(\chi, b) = 0$ in $\Br(L)$ if and only if $b \in N_{M/L}(M^\times)$. Indeed, from the periodic resolution for $\Gal(M/L)$ we identify $H^2(\Gal(M/L), M^\times)$ with $L^\times / N_{M/L}(M^\times)$ via $(\chi, b) \mapsto [b]$, and inflation $H^2(\Gal(M/L), M^\times) \to \Br(L)$ is injective by Hilbert's Theorem~90.

\begin{lemma}\label{lem:residue-test}
Let $F/k$ be a finitely generated field extension and let $\alpha \in \Br(F)[p]$ be tame at every divisorial valuation of $F/k$. Then for every divisorial valuation $v$ of $F/k$, the residue character $\partial_v \alpha \in H^1(\kappa(v), \mathbb{Z}/p)$ is unramified at every divisorial valuation of $\kappa(v)/k$.
\end{lemma}

\begin{proof}
Set $E = \kappa(v)$ and $R = \mathcal{O}_{F,v}$, and fix a uniformizer $t \in R$ of $v$. We break the proof into three parts: first we descend \eqref{eq:tame-split} to a standard \'etale chart $A$ of $(E[t]_{(t)}, (t))$, next we construct two Gauss-valuation pullbacks $\phi_1, \phi_2$ that cancel $\beta$ and give us $(\chi, T) = 0$, and last we use the derivation $d/dT$ on $h(T)^{\sep}$ to rule out ramification of $\chi$.

First we identify the henselization $F_v^h$. Observe that $E/k$ is finitely generated: lifting a transcendence basis of $E/k$ to $R$ and adjoining $t$ gives us a purely transcendental subfield of $F$ of transcendence degree $\trdeg_k E + 1 = \trdeg_k F$, over which $F$ is finite, so $E$ is finite over the residue field of that basis. Since $k$ is perfect and $E/k$ is finitely generated, we pick a separating transcendence basis of $E/k$. We lift it to $R$ and write $E_0 \subset F$ for the subfield it generates over $k$, so that $E$ is finite separable over $E_0$. Applying Hensel's lemma in $R^h$, we lift $E/E_0$ uniquely to a coefficient field $E \subset R^h$.

We verify that
\begin{equation}\label{eq:hensel-id}
 F_v^h = E(t)^h_{(t)}.
\end{equation}
Since $v$ is divisorial, $F$ is finite over $E_0(t)$. Since $R_0 = E_0[t]_{(t)}$ is a localization of a finitely generated $k$-algebra, it is excellent. Its integral closure $S$ in $F$ is a finite $R_0$-module, and $R$ is the localization of $S$ at the maximal ideal of $v$. Once we base-change along $R_0 \to R_0^h$, we see that $S \otimes_{R_0} R_0^h$ splits as a finite product of henselian local rings, one of which is $R^h$. Thus $R^h$ is finite free over $R_0^h$. Since $t$ is a uniformizer of both $R_0^h$ and $R^h$, Nakayama's lemma gives us
\[
 \rk_{R_0^h}(R^h) = \dim_{E_0}(R^h / t R^h) = [E : E_0].
\]
On the other hand, the subring $E[t]_{(t)}^h \subset R^h$ is finite \'etale of rank $[E : E_0]$ over $R_0^h$ and surjects onto $R^h / t R^h = E$, so we have $R^h = E[t]_{(t)}^h$, which gives \eqref{eq:hensel-id}.

Since $E[t]_{(t)}^h$ is the filtered colimit of pointed \'etale neighborhoods of $(E[t]_{(t)}, (t))$ with residue field $E$, and since $F$ is finitely generated over $E_0(t)$ while $\Br$ commutes with filtered colimits of fields, we pick an integral standard \'etale neighborhood $(A, \mathfrak{q})$ of $(E[t]_{(t)}, (t))$ with $\kappa(\mathfrak{q}) = E$ whose fraction field $P = \Frac(A) \subset F_v^h$ contains $F$ and already satisfies \eqref{eq:tame-split} in $\Br(P)$. We write
\[
 A = \bigl(E[t]_{(t)}[X]/(g(t, X))\bigr)_{h(t, X)},
\]
where $g \in E[t]_{(t)}[X]$ is monic in $X$, $g(0, a) = 0$ for some $a \in E$, $g_X(0, a) \ne 0$, and $h(0, a) \ne 0$.

Next we build two Gauss-valuation substitutions (see Figure~\ref{fig:gauss}(b)). Fix a divisorial valuation $u$ of $E/k$ with uniformizer $\pi \in E$, and let $T$ be an indeterminate. Let $w$ be the Gauss extension of $u$ to $E(T)$, which is defined by $w(\sum c_i T^i) = \min_i u(c_i)$, so that $\pi$ is still a uniformizer of $w$ and the residue field is $\kappa(u)(T)$ with $T$ transcendental over $\kappa(u)$. Put $L = E(T)_w^h$. From Lemma~\ref{lem:hensel-single} in Appendix~\ref{app:hensel}, we obtain for all sufficiently large integers $N$ two $E$-embeddings $\phi_1, \phi_2 \colon P \hookrightarrow L$ that satisfy
\begin{equation}\label{eq:two-subst}
 \phi_1(t) = \pi^N T, \qquad \phi_2(t) = \pi^N T^2.
\end{equation}

For $i \in \{1, 2\}$, we show that the pullback $w_i$ of $w$ along $\phi_i|_F \colon F \hookrightarrow L$ is a divisorial valuation of $F/k$. Since $P$ is finite over $E(t)$, it is finitely generated over $k$ with $\trdeg_k P = \trdeg_k E + 1 = \trdeg_k F$, so $P/F$ is finite. Since $P$ is algebraic over $E(t)$, $E(T)$ is algebraic over $E(\phi_i(t))$, and $L$ is algebraic over $E(T)$, we see that $L$ is algebraic over $\phi_i(F)$. Restricting $w$ to $F$ gives us a discrete valuation $w_i$ (nontrivial since $w_i(t) = N > 0$) such that $\kappa(w) = \kappa(u)(T)$ is algebraic over $\kappa(w_i)$. Hence we have
\[
 \trdeg_k \kappa(w_i) = \trdeg_k \kappa(u)(T) = (\trdeg_k E - 1) + 1 = \trdeg_k F - 1,
\]
and therefore $w_i$ is divisorial over $k$.

Put $L' = E(T)_w^{\sh}$. For $i \in \{1, 2\}$, once we pick a compatible geometric closed point, we obtain an embedding $F_{w_i}^{\sh} \hookrightarrow L'$ extending $\phi_i|_F$. Since $\alpha$ is tame at $w_i$, we have $\phi_i(\alpha) = 0$ in $\Br(L')$. Since both $\phi_1$ and $\phi_2$ restrict to the identity on $E \subset P$, the constant term $\beta \in \Br(E)[p]$ and the character $\chi \in H^1(E, \mathbb{Z}/p)$ in \eqref{eq:tame-split} have the same image under $\phi_1$ and $\phi_2$. Subtracting $\phi_1(\alpha) = 0$ from $\phi_2(\alpha) = 0$ in $\Br(L')$, we obtain
\begin{equation}\label{eq:chi-T-zero}
 0 = (\chi, \pi^N T^2) - (\chi, \pi^N T) = (\chi, T) \qquad \text{in } \Br(L').
\end{equation}

Last, we use a norm-derivation test to show that $\chi$ is unramified at $u$. Fix $H = E_u^{\sh} \hookrightarrow L'$ with compatible geometric points and set $h = \kappa(u)^{\sep}$. The residue fields of $H$ and $L'$ are $h$ and $h(T)^{\sep}$, and $\pi$ is a common uniformizer of both discrete valuation rings $\mathcal{O}_H$ and $\mathcal{O}_{L'}$.

Suppose for contradiction that $\chi$ is ramified at $u$, so $\chi|_H \ne 0$ in $H^1(H, \mathbb{Z}/p)$. Then $\chi|_H$ cuts out a cyclic Galois extension $M/H$ of degree $p$. Since $M/H$ is finite separable, its trace pairing is nondegenerate, and we see that the integral closure $\mathcal{O}_M$ of $\mathcal{O}_H$ in $M$ sits between the free $\mathcal{O}_H$-lattice spanned by an integral field basis and its trace-dual lattice. Since $\mathcal{O}_H$ is a discrete valuation ring (hence a PID), $\mathcal{O}_M$ is a finite free $\mathcal{O}_H$-module of rank $p$. Since $\mathcal{O}_H$ is henselian, $\mathcal{O}_M$ is a discrete valuation ring with $e(M/H)[h_M : h] = p$, where $h_M$ is the residue field of $\mathcal{O}_M$. Since $h$ is separably closed, we are in one of two cases:
\begin{enumerate}
\item[(a)] $e(M/H) = p$ and $h_M = h$. Since $\pi$ is also a uniformizer of $L'$, any uniformizer of $M$ has valuation $1/p$ for $w$, so $M L' / L'$ still has degree $p$, ramification index $p$, and residue field $h(T)^{\sep}$.
\item[(b)] $e(M/H) = 1$ and $h_M / h$ is purely inseparable of degree $p$. Since $h(T)^{\sep}/h$ is separable (purely transcendental followed by separable algebraic), $h_M$ and $h(T)^{\sep}$ are linearly disjoint over $h$. Hence $h_M h(T)^{\sep}$ has degree $p$ over $h(T)^{\sep}$, so $M L' / L'$ again has degree $p$ with residue field $h_M h(T)^{\sep}$.
\end{enumerate}

In either case, $M L' / L'$ is a cyclic degree-$p$ extension that is cut out by $\chi|_{L'}$. From \eqref{eq:chi-T-zero} and the cyclic norm criterion, we obtain an element $z \in (M L')^\times$ with $N_{M L' / L'}(z) = T$. Since $\mathcal{O}_{L'}$ is henselian, all $\Gal(M L' / L')$-conjugates of $z$ have the same valuation, so from $w(T) = 0$ we see that $z \in \mathcal{O}_{M L'}^\times$. In addition, $\Gal(M L' / L')$ acts trivially on the residue field $k_{M L'}$: in case~(a) we have $k_{M L'} = h(T)^{\sep}$, whereas in case~(b) the extension $k_{M L'} / h(T)^{\sep}$ is purely inseparable. Thus all $p$ conjugates of $z$ reduce to the same element $\bar{z} \in k_{M L'}$, and we obtain
\[
 T = \overline{N_{M L' / L'}(z)} = \bar{z}^p \in (k_{M L'})^p.
\]
In case~(a), we have $(k_{M L'})^p = (h(T)^{\sep})^p$. In case~(b), since $[h_M : h] = p$ is purely inseparable, we have $h_M^p \subset h$, so $(k_{M L'})^p = h_M^p (h(T)^{\sep})^p \subset h \cdot (h(T)^{\sep})^p \subset h(T)^{\sep}$. Let $D = d/dT$ be the unique $h$-derivation on $h(T)^{\sep}$ that extends $d/dT$ on $h(T)$. Since $D$ vanishes on both $h$ and $(h(T)^{\sep})^p$, it vanishes on $h \cdot (h(T)^{\sep})^p$, whence $D(\bar{z}^p) = 0$. That contradicts $D(T) = 1 \ne 0$, so $\chi$ is unramified at $u$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{fig2_gauss_ramification.pdf}
\caption{Valuation-cone geometry behind our wild-ramification test. \textbf{(a)}~In Example~\ref{ex:sharpness}, the order-$p$ Brauer class $\alpha = (\chi, 1 + x^p y)$ on $\mathbb{P}^1_k \times \mathbb{P}^1_k$ is tame along both model prime divisors $D_x = \{x = 0\}$ and $D_\infty = \{y = \infty\}$ (green axes), while its residue $-\chi$ along $D_\infty$ is wildly ramified at $x = 0$. Along the interior Gauss valuation ray $v(y^{-1}) = p\,v(x)$ (red, drawn for $p = 3$), we catch that wild ramification since $1 + T \notin (k(T)^{\sep})^p$. \textbf{(b)}~In Lemma~\ref{lem:residue-test}, we work inside the monomial valuation quadrant $(v(\pi), v(t))$ on $E[t]$: once $N$ exceeds the Hensel rescaling threshold $N_0(K_0)$ of Lemma~\ref{lem:hensel-single}, our two substitutions $\phi_1(t) = \pi^N T$ and $\phi_2(t) = \pi^N T^2$ on the slope-$N$ ray have the same constant term $\beta$, so when we subtract them we isolate $(\chi, T) = 0$ in $\Br(L')$ and apply $d/dT$ to rule out ramification of $\chi$ at $u$.}
\label{fig:gauss}
\end{figure}

\begin{example}[Sharpness: a single smooth proper model does not suffice]\label{ex:sharpness}
Let $F = k(x, y)$ be the function field of $\mathbb{P}^1_k \times \mathbb{P}^1_k$ and let $\chi \in H^1(k(x), \mathbb{Z}/p)$ be the Artin--Schreier character of $z^p - z = 1/x$. We consider the class
\[
 \alpha = (\chi, 1 + x^p y) \in \Br(F)[p],
\]
illustrated in Figure~\ref{fig:gauss}(a). We check that $\alpha$ is tame at every prime divisor of $\mathbb{P}^1_k \times \mathbb{P}^1_k$. Away from $x = 0$, the character $\chi$ is unramified and vanishes over the strict henselization of every prime divisor other than $\{x = 0\}$. At $x = 0$, the extension $z^p - z = 1/x$ is totally ramified of degree $p$ because $v_x(z) = -1/p$. In the henselization $F_{x=0}^h$, we apply Hensel's lemma to find an element $b$ that reduces to $1$ modulo $x$ and satisfies $b^{p-1}(b - 1) = xy$. Computing the norm from the Artin--Schreier extension (which holds for $p = 2$ as well, since $-1 = 1$), we obtain
\[
 N(1 + x b z) = 1 - (xb)^{p-1} + \frac{(xb)^p}{x} = 1 + x^{p-1} b^{p-1}(b - 1) = 1 + x^p y,
\]
so $\alpha$ vanishes already in $\Br(F_{x=0}^h)$ and hence in $\Br(F_{x=0}^{\sh})$.

However, the residue of $\alpha$ along $y = \infty$ is $-\chi$ on $k(x)$, which is wildly ramified at $x = 0$. One divisorial valuation missed by the prime divisors of $\mathbb{P}^1_k \times \mathbb{P}^1_k$ is the $x$-adic Gauss valuation centered at $(0, \infty)$ in the coordinates $(x, T)$ with $T = x^p y$. Over its strict henselization, the extension $z^p - z = 1/x$ stays totally ramified of degree $p$, while $1 + T$ cannot be a norm because its residue $1 + T$ is not a $p$-th power in $k(T)^{\sep}$. Thus testing tameness only at the prime divisors of a single smooth proper model does not imply Lemma~\ref{lem:residue-test}, even on a smooth projective surface.
\end{example}

\section{Finiteness on a fixed open variety}\label{sec:fixed-open}

From here on, we fix a finite field $k$ of characteristic $p > 0$. For any smooth integral $k$-variety $V$ with function field $F = k(V)$, we study the subgroup
\[
 T(V) = \ker\Biggl(\Br(V) \longrightarrow \prod_{v \in \divVal(F)} \Br(F_v^{\sh})\Biggr)
\]
of Theorem~\ref{thm:fixed-open}. Here $v$ runs over all divisorial valuations of $F/k$, whether or not $v$ has a center on $V$. Whenever $X$ is a regular integral Noetherian scheme with function field $F$, we use Brauer purity \cite[Theorem~1.2]{Ces},
\begin{equation}\label{eq:brauer-purity}
 \Br(X) = \bigcap_{x \in X^{(1)}} \Br(\mathcal{O}_{X, x}) \qquad \text{inside } \Br(F),
\end{equation}
where $X^{(1)}$ is the set of codimension-$1$ points of $X$; this identity holds on the $p$-primary part as well.

At $\ell = p$, we prove Theorem~\ref{thm:fixed-open} once we pass from $V$ to a generically \'etale de Jong alteration $V' \to V$ inside a smooth projective variety $Y$ with strict normal crossings boundary. Because $[k(V') : k(V)]$ may be divisible by $p$, corestriction does not give us the $p$-primary pullback kernel. Instead, for every finite separable extension $E/F$, we bound $\ker(\Br(V) \to \Br(E))$ directly in Lemma~\ref{lem:separable-kernel}, with no assumption that $p \nmid [E : F]$.

\begin{lemma}\label{lem:separable-kernel}
For every finite separable field extension $E/F$, the kernel of the restriction map $\Br(V) \to \Br(E)$ is finite.
\end{lemma}

\begin{proof}
Pick a finite Galois closure $L/F$ of $E/F$ and set $G = \Gal(L/F)$. Over a nonempty dense open subscheme $V_0 \subset V$, we normalize $V_0$ in $L$ to get a finite \'etale Galois cover $W \to V_0$ with group $G$. Since $V$, $V_0$, and $W$ are regular integral Noetherian schemes, \cite[Corollary~1.8]{Groth-BrII} gives us (see also \cite[Theorem~3.5.4, p.~88]{CTS}) that $\Br(V) \to \Br(V_0)$ and $\Br(W) \to \Br(L)$ are injective. Hence we embed $\ker(\Br(V) \to \Br(E))$ into $\ker(\Br(V_0) \to \Br(W))$.

For the finite \'etale Galois cover $W \to V_0$, we use the Cartan--Leray spectral sequence
\[
 E_2^{a,b} = H^a\bigl(G, H^b_{\et}(W, \Gm)\bigr) \Longrightarrow H^{a+b}_{\et}(V_0, \Gm),
\]
from which we obtain a finite filtration on $\ker\bigl(H^2_{\et}(V_0, \Gm) \to H^2_{\et}(W, \Gm)\bigr)$ whose graded pieces are subquotients of
\[
 H^2\bigl(G, \Gamma(W, \mathcal{O}_W^\times)\bigr)
 \qquad \text{and} \qquad
 H^1\bigl(G, \Pic(W)\bigr).
\]
Since $W$ is normal and of finite type over $\Spec \mathbb{Z}$, Kahn \cite[Th\'eor\`eme~1(a) and Corollaire~1, p.~396]{Kahn} showed that both $\Gamma(W, \mathcal{O}_W^\times)$ and $\Pic(W)$ are finitely generated abelian groups. Given a finite group $G$ and any finitely generated $\mathbb{Z}[G]$-module $M$, every group $H^i(G, M)$ with $i > 0$ is finitely generated and killed by $|G|$, so it is finite. Therefore $\ker(\Br(V_0) \to \Br(W))$ is finite, and $\ker(\Br(V) \to \Br(E))$ is finite as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed-open}]
First we reduce to prime torsion. If $m > 1$ and $\ell$ is a prime that divides $m$, multiplication by $\ell$ sends $T(V)[m]$ into $T(V)[m/\ell]$ with kernel $T(V)[\ell]$. By induction on the number of prime factors of $m$, it suffices to prove that $T(V)[\ell]$ is finite for every prime $\ell$.

Suppose first that $\ell \ne p$. From the \'etale Kummer sequence $1 \to \mu_\ell \to \Gm \xrightarrow{\ell} \Gm \to 1$ on $V_{\et}$, we see that $\Br(V)[\ell]$ is a quotient of $H^2_{\et}(V, \mu_\ell)$. Since $V$ is of finite type over the finite field $k$ and $\ell$ is invertible on $V$, we apply Deligne's finiteness theorem \cite[Th\'eor\`eme~1.1, p.~233]{SGA4.5} to $V_{\bar{k}} \to \Spec \bar{k}$ and see that $H^i_{\et}(V_{\bar{k}}, \mu_\ell)$ is finite for all $i \ge 0$. Since $\Gal(\bar{k}/k) \cong \widehat{\mathbb{Z}}$ has cohomological dimension~$1$, $H^a(\Gal(\bar{k}/k), -)$ vanishes for $a \ge 2$ and stays finite for $a = 0, 1$ on finite modules. From the Hochschild--Serre spectral sequence for $V_{\bar{k}} \to V$, we conclude that $H^2_{\et}(V, \mu_\ell)$ is finite; hence $\Br(V)[\ell]$ and $T(V)[\ell]$ are finite.

Assume now that $\ell = p$. We apply de Jong's alteration theorem \cite[Theorem~4.1 and Remark~4.2, p.~66]{dJ} to $V$ with $Z = \emptyset$. Since $k$ is perfect, we obtain a generically \'etale alteration $\varphi \colon V' \to V$ and an open immersion $V' \hookrightarrow Y$ into a smooth projective integral $k$-variety $Y$ whose complement $Y \setminus V'$ is a strict normal crossings divisor. Every irreducible component $D$ of $Y \setminus V'$ is then smooth and proper over $k$.

Write $E = k(V')$. Since $E/F$ is finite separable, any divisorial valuation $w$ of $E/k$ restricts to a divisorial valuation $v = w|_F$ of $F/k$, and once we pick compatible geometric closed points we find an embedding $F_v^{\sh} \hookrightarrow E_w^{\sh}$. Pulling back along $\varphi$, we map $T(V)[p]$ into $T(V')[p]$. By Lemma~\ref{lem:separable-kernel}, the kernel of that pullback is finite (with no condition that $p \nmid [E : F]$), so it suffices to show that $T(V')[p]$ is finite.

Let $D_1, \dots, D_r$ be the irreducible components of $Y \setminus V'$, and let $v_i$ be the divisorial valuation of $E$ attached to $D_i$. Since every class $\alpha \in T(V')[p]$ is tame at $v_i$, we attach via \eqref{eq:tame-exact} a residue character $\partial_{v_i}(\alpha) \in H^1(k(D_i), \mathbb{Z}/p)$. By Lemma~\ref{lem:residue-test}, $\partial_{v_i}(\alpha)$ is unramified at all divisorial valuations of $k(D_i)/k$, so it is unramified at all codimension-$1$ points of the smooth $k$-variety $D_i$. By Zariski--Nagata purity of the branch locus, the corresponding $\mathbb{Z}/p$-torsor over $k(D_i)$ extends uniquely to a finite \'etale $\mathbb{Z}/p$-torsor over $D_i$, which puts $\partial_{v_i}(\alpha)$ in $H^1_{\et}(D_i, \mathbb{Z}/p)$. From the Artin--Schreier sequence $0 \to \mathbb{Z}/p \to \mathcal{O}_{D_i} \xrightarrow{F - 1} \mathcal{O}_{D_i} \to 0$ on $(D_i)_{\et}$, we read off an exact sequence
\[
 H^0(D_i, \mathcal{O}_{D_i}) \longrightarrow H^1_{\et}(D_i, \mathbb{Z}/p) \longrightarrow H^1(D_i, \mathcal{O}_{D_i}).
\]
Since $D_i$ is proper over the finite field $k$, both outer terms are finite-dimensional $k$-vector spaces, hence finite, so $H^1_{\et}(D_i, \mathbb{Z}/p)$ is finite.

Thus our combined residue map
\[
 \partial = (\partial_{v_1}, \dots, \partial_{v_r}) \colon T(V')[p] \longrightarrow \bigoplus_{i=1}^r H^1_{\et}(D_i, \mathbb{Z}/p)
\]
has finite target. If $\alpha \in \ker(\partial)$, we have $\alpha \in \Br(V')$ and, by \eqref{eq:tame-exact}, $\alpha \in \Br(\mathcal{O}_{Y, D_i})$ for all $i = 1, \dots, r$. Applying Brauer purity \eqref{eq:brauer-purity} on $Y$, we land $\alpha$ inside $\Br(Y)[p]$.

Last, we show that $\Br(Y)[p]$ is finite for the smooth proper $\mathbb{F}_p$-variety $Y$. On $Y_{\et}$, every \'etale $Y$-scheme is smooth over $\mathbb{F}_p$ and hence reduced, so the $p$-th power map on $\Gm$ is injective. We set $Q \coloneqq \Gm / \Gm^p$ on $Y_{\et}$ and take the long exact cohomology sequence to get a surjection $H^1_{\et}(Y, Q) \twoheadrightarrow \Br(Y)[p]$. Viewing $Y$ over $\mathbb{F}_p$, where the relative Frobenius agrees with the absolute Frobenius $F_Y \colon Y \to Y$, we use Illusie's Cartier exact sequence \cite[Chap.~0, Corollaire~2.1.18, (2.1.19), p.~517]{Ill} on $Y_{\et}$:
\[
 0 \longrightarrow Q \xrightarrow{\ d\log\ } Z^1_Y \xrightarrow{\ 1 - C\ } \Omega^1_{Y/\mathbb{F}_p} \longrightarrow 0,
\]
where $Z^1_Y = \ker(d \colon \Omega^1_{Y/\mathbb{F}_p} \to \Omega^2_{Y/\mathbb{F}_p})$ and $C$ is the Cartier operator. Since $F_Y$ is a finite universal homeomorphism, pushforward along $F_Y$ is exact on $Y_{\et}$ and preserves \'etale cohomology. Since $(F_Y)_* d$ is $\mathcal{O}_Y$-linear, the sheaf $(F_Y)_* Z^1_Y = \ker\bigl((F_Y)_* \Omega^1_{Y/\mathbb{F}_p} \xrightarrow{(F_Y)_* d} (F_Y)_* \Omega^2_{Y/\mathbb{F}_p}\bigr)$ is a coherent $\mathcal{O}_Y$-module. By \'etale-to-Zariski comparison for coherent sheaves and properness of $Y$ over $\mathbb{F}_p$, we see that $H^0_{\et}(Y, \Omega^1_{Y/\mathbb{F}_p}) = H^0(Y, \Omega^1_{Y/\mathbb{F}_p})$ and $H^1_{\et}(Y, Z^1_Y) = H^1(Y, (F_Y)_* Z^1_Y)$ are finite-dimensional $\mathbb{F}_p$-vector spaces and hence finite. From the cohomology sequence of the Cartier sequence, we deduce that $H^1_{\et}(Y, Q)$ is finite, which shows that $\Br(Y)[p]$ is finite. Hence both $T(V')[p]$ and $T(V)[p]$ are finite.
\end{proof}

\section{Torsors and the dual abelian variety}\label{sec:dual}

Let $K$ be a finitely generated field of characteristic $p > 0$, and let $k$ be the algebraic closure of $\mathbb{F}_p$ in $K$. Fix an abelian variety $A/K$ and put $B = A^\vee$. From biduality $A \cong \Pic^0_{B/K}$ and the rigidified Poincar\'e bundle, we map each torsor $\xi \in H^1(K, A)$ to a normalized Brauer class $\psi(\xi) \in \Br(B)$ that is tame at every divisorial valuation of $K(B)$ once $\xi$ lies in $S_{\mathrm{div}}(A/K)$. After we shrink a smooth integral affine $k$-variety $U$ with function field $K$, we spread $A$ and $B$ out to dual abelian schemes $\mathcal{A}, \mathcal{B} \to U$. That one smooth model $U$ works for all torsors $\xi \in S_{\mathrm{div}}(A/K)$ at once.

\begin{proposition}\label{prop:dual}
There is a homomorphism $S_{\mathrm{div}}(A/K) \to T(\mathcal{B})$ with finite kernel. In particular, $S_{\mathrm{div}}(A/K)[m]$ is finite for every positive integer $m$.
\end{proposition}

\begin{proof}
First we build the normalized algebraic Brauer lift for an abelian scheme $f \colon X \to S$ over a Noetherian base $S$ with identity section $e \colon S \to X$. Since $f$ is proper and flat with $f_* \mathcal{O}_X = \mathcal{O}_S$ universally and has the section $e$, we have $f_* \Gm = \Gm$ universally, and by \cite[Proposition~2.5.2 and Remark~2.5.3, pp.~62--63]{CTS} we see that $\Pic_{X/S}$ agrees with its \'etale sheafification $R^1 f_* \Gm$ on $S_{\et}$. From the rigidified Poincar\'e bundle, we obtain a natural morphism of \'etale sheaves $X^\vee \to R^1 f_* \Gm$ on $S_{\et}$.

In the Leray spectral sequence $E_2^{a,b} = H^a_{\et}(S, R^b f_* \Gm) \Rightarrow H^{a+b}_{\et}(X, \Gm)$, our section $e^*$ splits $f^* \colon H^a_{\et}(S, \Gm) \to H^a_{\et}(X, \Gm)$, so every differential hitting the bottom row $E_r^{*,0}$ vanishes. In particular, $d_2 \colon E_2^{1,1} \to E_2^{3,0}$ is zero, and since no other differentials enter or leave $(1,1)$, we have $E_\infty^{1,1} = E_2^{1,1} = H^1_{\et}(S, R^1 f_* \Gm)$. Using $e^*$, we split the kernel of the edge map $H^2_{\et}(X, \Gm) \to H^0_{\et}(S, R^2 f_* \Gm)$ as
\[
 \ker\bigl(H^2_{\et}(X, \Gm) \longrightarrow H^0_{\et}(S, R^2 f_* \Gm)\bigr)
 = f^* H^2_{\et}(S, \Gm) \oplus \ker\bigl(e^* \colon \ker(\text{edge}) \longrightarrow H^2_{\et}(S, \Gm)\bigr).
\]
We thereby identify $H^1_{\et}(S, R^1 f_* \Gm)$ canonically and injectively with the subgroup of $H^2_{\et}(X, \Gm)$ that is killed by both the edge map and $e^*$ (we normalize any lift $b$ by replacing it with $b - f^*(e^* b)$). Once we compose with the map from $X^\vee \to R^1 f_* \Gm$, we obtain a homomorphism
\begin{equation}\label{eq:iota-map}
 \iota_{X/S} \colon H^1_{\et}(S, X^\vee) \longrightarrow H^1_{\et}(S, R^1 f_* \Gm) \lhook\joinrel\longrightarrow H^2_{\et}(X, \Gm)
\end{equation}
whose second arrow is injective. Since both the Leray spectral sequence and $e^*$ are natural, $\iota_{X/S}$ is functorial under base change $S' \to S$ between Noetherian schemes.

Now we apply \eqref{eq:iota-map} to $B \to \Spec K$ (whose dual is $B^\vee \cong A$ by biduality) and compose with $\Br(B) \hookrightarrow \Br(K(B))$ to get a homomorphism
\[
 \psi \colon H^1(K, A) \longrightarrow H^1\bigl(K, \Pic(B_{K^{\sep}})\bigr)
 \lhook\joinrel\longrightarrow \Br(B) \lhook\joinrel\longrightarrow \Br(K(B)),
\]
where $\Pic_{B/K}(K^{\sep}) = \Pic(B_{K^{\sep}})$ because $B$ has the $K$-rational point $0$. We next show that $\ker(\psi)$ is finite. By \cite[Theorem~4.1.1(i),(iii), p.~104]{CTS}, we have a short exact sequence of $\Gal(K^{\sep}/K)$-modules
\[
 0 \longrightarrow A(K^{\sep}) \longrightarrow \Pic(B_{K^{\sep}}) \longrightarrow \NS(B_{K^{\sep}}) \longrightarrow 0
\]
in which $\NS(B_{K^{\sep}}) = \NS(B_{\overline{K}})$ is a finitely generated abelian group. Thus $\NS(B_{K^{\sep}})^{\Gal(K^{\sep}/K)}$ is finitely generated, and its image in $H^1(K, A)$ under the connecting map is $\ker(\psi)$. Since every class in $H^1(K, A)$ is torsion (every torsor splits over a finite separable extension) and any torsion quotient of a finitely generated abelian group is finite, we see that $\ker(\psi)$ is finite.

Next we show that $\alpha \coloneqq \psi(\xi) \in \Br(B)$ extends to $\Br(\mathcal{B})$ whenever $\xi \in S_{\mathrm{div}}(A/K)$. By Brauer purity \eqref{eq:brauer-purity} on the smooth integral $k$-scheme $\mathcal{B}$, it suffices to show that $\alpha \in \Br(\mathcal{O}_{\mathcal{B}, x})$ for every $x \in \mathcal{B}^{(1)}$. If $x$ dominates $U$, we have $\mathcal{O}_{\mathcal{B}, x} = \mathcal{O}_{B, x}$ and $\alpha \in \Br(B) \subset \Br(\mathcal{O}_{B, x})$. Otherwise, since $\mathcal{B} \to U$ is flat, $x$ lies over a codimension-$1$ point $y \in U^{(1)}$. Put $R = \mathcal{O}_{U, y}$, which is the discrete valuation ring of a divisorial valuation $v_y \in \divVal(K)$, and let $j \colon \Spec K \hookrightarrow \Spec R$ be the generic inclusion. We have $j_* A = \mathcal{A}_R$ on $(\Spec R)_{\et}$: at the geometric closed point we have $\mathcal{A}_R(R^{\sh}) = A(\Frac R^{\sh})$ from the valuative criterion of properness, and at the geometric generic point both stalks equal $A(K^{\sep})$. From the Leray spectral sequence for $j$, we derive an exact sequence
\[
 0 \longrightarrow H^1_{\et}(R, \mathcal{A}_R) \longrightarrow H^1(K, A) \longrightarrow H^0_{\et}(R, R^1 j_* A).
\]
At the geometric generic point $\Spec K^{\sep}$, the stalk of $R^1 j_* A$ is $H^1(K^{\sep}, A) = 0$; at the geometric closed point, it is $H^1(K_{v_y}^{\sh}, A)$. Since $\xi \in S_{\mathrm{div}}(A/K)$, the image of $\xi$ vanishes at both stalks and therefore vanishes in $H^0_{\et}(R, R^1 j_* A)$. Thus we lift $\xi$ to a class $\tilde{\xi} \in H^1_{\et}(R, \mathcal{A}_R)$. Applying \eqref{eq:iota-map} to $\mathcal{B}_R \to \Spec R$, we obtain a class $\iota_{\mathcal{B}_R / R}(\tilde{\xi}) \in H^2_{\et}(\mathcal{B}_R, \Gm) = \Br(\mathcal{B}_R)$ (since $\mathcal{B}_R$ is regular; see \cite[Proposition~1.4]{Groth-BrII} and \cite[Lemma~3.5.2, p.~88]{CTS}) that restricts to $\alpha$ on $B$. Since $\mathcal{O}_{\mathcal{B}, x}$ is a local ring of $\mathcal{B}_R$, we have $\alpha \in \Br(\mathcal{O}_{\mathcal{B}, x})$, and purity puts $\alpha$ in $\Br(\mathcal{B})$.

Last, we show that $\alpha$ vanishes in $\Br(K(B)_w^{\sh})$ for every divisorial valuation $w$ of $K(B)/k$, whether or not $w$ has a center on $\mathcal{B}$.
\begin{itemize}
\item If $w$ is trivial on $K$, the ring $\mathcal{O}_{K(B), w}$ contains $K$. Since $B$ is proper over $K$, we obtain a morphism $\Spec \mathcal{O}_{K(B), w} \to B$ from the valuative criterion. Pulling back $\alpha \in \Br(B)$, we see that $\alpha$ lies in $\Br(\mathcal{O}_{K(B), w})$, so it vanishes in $\Br(K(B)_w^{\sh})$ because $\Br(\mathcal{O}_{K(B), w}^{\sh}) = 0$ by \cite[Theorem~3.4.2(ii), p.~86]{CTS}.
\item If $w$ is nontrivial on $K$, its restriction $v = w|_K$ is a rank-$1$ discrete valuation since $w(K^\times)$ is a nonzero subgroup of $\mathbb{Z}$. Applying Abhyankar's inequality first to $K(B)/K$ and next to $K/k$, we find
\[
 \trdeg_k K - 1 = \trdeg_k \kappa(w) - \dim B \le \trdeg_k \kappa(v) \le \trdeg_k K - 1,
\]
where the first equality comes from $\trdeg_k \kappa(w) = \trdeg_k K(B) - 1 = \trdeg_k K + \dim B - 1$. Equality holds throughout, so $v \in \divVal(K)$. Once we choose a compatible embedding of separable closures of residue fields, we obtain a local map $\mathcal{O}_{K,v}^{\sh} \to \mathcal{O}_{K(B),w}^{\sh}$ and a field embedding $K_v^{\sh} \hookrightarrow K(B)_w^{\sh}$ over $K$. Since $\xi \in S_{\mathrm{div}}(A/K)$ maps to $0$ in $H^1(K_v^{\sh}, A)$, we deduce from functoriality of $\psi$ under base change to $K_v^{\sh}$ that $\alpha$ vanishes in $\Br(B_{K_v^{\sh}})$ and hence in $\Br(K(B)_w^{\sh})$.
\end{itemize}
We have therefore proved that $\alpha \in T(\mathcal{B})$, which gives us our homomorphism $S_{\mathrm{div}}(A/K) \to T(\mathcal{B})$ with finite kernel $\ker(\psi) \cap S_{\mathrm{div}}(A/K)$. For any integer $m \ge 1$, this homomorphism maps $S_{\mathrm{div}}(A/K)[m]$ into the finite group $T(\mathcal{B})[m]$ of Theorem~\ref{thm:fixed-open} with finite kernel, hence $S_{\mathrm{div}}(A/K)[m]$ is finite.
\end{proof}

From Proposition~\ref{prop:dual}, we obtain Theorem~\ref{thm:dual-torsion} at once.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main-proof}

Here we put Theorem~\ref{thm:dual-torsion} together with the positive-characteristic Tate conjecture for divisors \cite{OpenAI-Div} and the comparison results of Ertl, Keller, and Qin \cite{EKQ} to prove Theorem~\ref{thm:main}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $d = \trdeg_{\mathbb{F}_p} K$ and let $k$ be the algebraic closure of $\mathbb{F}_p$ in $K$, of cardinality $q$.

Suppose first that $d = 0$, so $K = k$ is finite. Since $A$ is a connected algebraic group over $k$, Lang's theorem \cite[Theorem~2, p.~557]{Lang56} gives us $H^1(k, A) = 0$. Hence $S_{\mathrm{div}}(A/k) = 0$ is finite, and every subgroup in part~(ii) is trivial. For part~(iii), $A(k)$ is finite, so $\rk A(k) = 0$. On the analytic side, taking $U = \Spec k$ in \eqref{eq:L-func} gives us
\[
 \Phi_1(A/k, s) = \det\bigl(1 - \sigma_k^{-1} q^{-s} \mid H^1_{\et}(A_{\bar{k}}, \mathbb{Q}_\ell)\bigr)^{-1}.
\]
By Weil's Riemann hypothesis for abelian varieties over finite fields, every eigenvalue of $\sigma_k^{-1}$ on $H^1_{\et}(A_{\bar{k}}, \mathbb{Q}_\ell)$ has complex absolute value $q^{1/2} > 1$ (and when $\dim A = 0$, the determinant is $1$). The denominator is nonzero at $s = 0$, so we have $\ord_{s = 0} \Phi_1(A/k, s) = 0 = \rk A(k)$.

Assume now that $d \ge 1$, and put $B = A^\vee$. Once we pick an ample line bundle on $A$ over $K$, we obtain a $K$-isogeny $\phi \colon A \to B$ and a quasi-inverse $K$-isogeny $\eta \colon B \to A$ that satisfy $\eta \circ \phi = [n]_A$ and $\phi \circ \eta = [n]_B$ for some integer $n \ge 1$ (we need neither separability nor a principal polarization). Since $k$ is algebraically closed in $K$, we pick a smooth geometrically connected integral affine $k$-variety $U$ with function field $K$ over which $A, B, \phi, \eta$ spread out to dual abelian schemes $\mathcal{A}, \mathcal{B} \to U$ and $U$-isogenies $\phi \colon \mathcal{A} \to \mathcal{B}$ and $\eta \colon \mathcal{B} \to \mathcal{A}$ with $\eta \circ \phi = [n]_{\mathcal{A}}$ and $\phi \circ \eta = [n]_{\mathcal{B}}$.

By \cite[Main Theorem, p.~1]{OpenAI-Div}, the Tate conjecture $T^1(\mathcal{X}/k', \ell)$ for divisors holds for every smooth projective variety $\mathcal{X}$ over every finite field $k'$ of characteristic $p$ and every prime $\ell \ne p$. Applying Ertl--Keller--Qin \cite[Corollary~4.12(iii), pp.~55--56]{EKQ} to the smooth projective geometrically connected variety $B/K$ with our model $\mathcal{B} \to U$, we deduce Conjecture~(B+S-D) for $B/K$:
\[
 \rk \Pic^0_{B/K}(K) = \ord_{s = d} \Phi_1(\mathcal{B}/U, s).
\]
By biduality, $\Pic^0_{B/K} \cong A$, so the left-hand side is $\rk A(K)$. On the right-hand side, at each closed point $y \in |U|$, the maps $\phi_y^*$ and $\eta_y^*$ on $H^1_{\et}(-, \mathbb{Q}_\ell)$ compose in both orders to multiplication by $n \ne 0$, so they are isomorphisms of $\Gal(\overline{\kappa(y)}/\kappa(y))$-representations. Thus $P_{y,1}(\mathcal{B}_y, T) = P_{y,1}(\mathcal{A}_y, T)$ for all $y \in |U|$, whence $\Phi_1(\mathcal{B}/U, s) = \Phi_1(\mathcal{A}/U, s)$. Since shrinking $U$ does not change the order of vanishing at $s = d$ by \cite[Proposition~1.2, p.~8]{EKQ}, we deduce part~(iii):
\[
 \rk A(K) = \ord_{s = d} \Phi_1(A/K, s).
\]

For part~(i), we take the strict all-discrete Tate--Shafarevich group of \cite[Introduction, p.~3, and Notation, p.~7]{EKQ}:
\[
 \Sha(A/K) \coloneqq \ker\Biggl(H^1(K, A) \longrightarrow \prod_{v \in \discVal(K)} H^1(K_v^{\sh}, A)\Biggr) \subset S_{\mathrm{div}}(A/K).
\]
Since Conjecture~(B+S-D) holds for $A/K$, we know from Ertl--Keller--Qin \cite[Theorem~A, (4)$\Rightarrow$(3), p.~4]{EKQ} that $\Sha(A/K)$ has finite exponent. By \cite[Proposition~3.32(ii), p.~46]{EKQ}, the cokernel of $\Sha(A/K) \hookrightarrow S_{\mathrm{div}}(A/K)$ has finite exponent too. Multiplying the exponents of the subgroup and the quotient, we find an integer $M \ge 1$ such that
\[
 S_{\mathrm{div}}(A/K) = S_{\mathrm{div}}(A/K)[M].
\]
By Theorem~\ref{thm:dual-torsion} (Proposition~\ref{prop:dual}), $S_{\mathrm{div}}(A/K)[M]$ is finite, which proves part~(i).

Last, we deduce part~(ii) from part~(i). It suffices to check that for any $v \in \divVal(K)$ and any $\xi \in H^1(K, A)$, if $\xi$ vanishes in $H^1(L_v, A)$, then it vanishes in $H^1(K_v^{\sh}, A)$. When $K \subset L_v \subset K_v^{\sh}$, this is immediate by functoriality. When $L_v = \widehat{K}_v$, we represent $\xi$ by a smooth $A$-torsor $P$ over $K$ of dimension $g = \dim A$ (the case $g = 0$ is trivial). Since $\xi$ vanishes in $H^1(\widehat{K}_v, A)$, we have a point $x_0 \in P(\widehat{K}_v)$; by Lemma~\ref{lem:hensel-multi} in Appendix~\ref{app:hensel}, we find a point in $P(K_v^h) \subset P(K_v^{\sh})$; hence $\xi$ maps to $0$ in $H^1(K_v^{\sh}, A)$. Therefore the kernel in part~(ii) sits inside the finite group $S_{\mathrm{div}}(A/K)$ and is finite.
\end{proof}

\section{Discussion}\label{sec:discussion}

In Theorem~\ref{thm:main}, we proved both the Birch--Swinnerton-Dyer rank equality and finiteness of $S_{\mathrm{div}}(A/K)$ and $\Sha(A/K)$, including their $p$-primary parts, for every finitely generated field $K$ of characteristic $p > 0$ and every reduction type of $A$. For Theorems~\ref{thm:fixed-open} and~\ref{thm:dual-torsion}, we used neither the Tate conjecture nor resolution of singularities. Instead, we passed to a de Jong alteration \cite{dJ}, and we used Lemma~\ref{lem:residue-test} so that we bound all wild boundary residues on one smooth open model $U$ over which $A$ and $A^\vee$ extend to abelian schemes $\mathcal{A}, \mathcal{B} \to U$. Notice that this works even when torsors in $S_{\mathrm{div}}(A/K)$ fail to extend over a compactification of $U$.

Below we note three open problems on $S_{\mathrm{div}}(A/K)$ and $T(V)[p]$ that sit beyond our proof.

\begin{conjecture}[Higher-dimensional leading-term formula with bad reduction]\label{conj:leading-term}
Let $K$ be a finitely generated field of characteristic $p > 0$ of transcendence degree $d \ge 2$ with full finite constant field $k$ of cardinality $q$, and let $A$ be an abelian variety over $K$ with arbitrary bad reduction. For a completed $L$-function $\Phi_1^*(A/K, s)$ attached to a regular or altered projective model $X$ of $K$ (incorporating the boundary Euler factors along $X \setminus U$), the leading coefficient
\[
 \lim_{s \to d} \bigl(1 - q^{d - s}\bigr)^{-\rk A(K)} \Phi_1^*(A/K, s)
\]
is given by an explicit arithmetic formula in terms of $|S_{\mathrm{div}}(A/K)|$ (or $|\Sha(A/K)|$), the height regulator on $A(K)$, the torsion orders of $A(K)$ and $A^\vee(K)$, and local Tamagawa and bad-reduction factors along the boundary of $X$, generalizing Keller \cite[Theorem~2.7.19]{Keller19} (everywhere good reduction, prime-to-$p$) and Kato--Trihan \cite{KT03} ($d = 1$, including the $p$-part).
\end{conjecture}

Since Theorem~\ref{thm:main} gives us finiteness of $S_{\mathrm{div}}(A/K)$ and $\Sha(A/K)$ with no hypothesis on reduction, both $|S_{\mathrm{div}}(A/K)|$ and $|\Sha(A/K)|$ are finite integers in every transcendence degree $d$. The order of vanishing $\ord_{s=d} \Phi_1(\mathcal{A}/U, s)$ does not change when we shrink $U$ by \cite[Proposition~1.2]{EKQ}, whereas the leading coefficient at $s = d$ depends on the boundary Euler factors along $X \setminus U$. When $d \ge 2$ and $A$ has bad reduction, we have no canonical N\'eron model over $X$, and when we pass to a de Jong alteration of $X$, we change both the base degree and the cohomology of the model, so we do not know how to isolate the exact $p$-adic Tamagawa and regulator factors along $X \setminus U$.

\begin{openquestion}[{Effective bounds for $T(V)[p]$ and $S_{\mathrm{div}}(A/K)$}]\label{oq:effective}
Given a smooth integral variety $V$ over a finite field $k$ of characteristic $p$ (or an abelian scheme $\mathcal{A} \to U$ over a smooth affine $k$-variety $U$), can we bound $|T(V)[p]|$ and $|S_{\mathrm{div}}(A/K)[p]|$ explicitly in terms of the dimension, the projective degree of a chosen embedding, the $\ell$-adic Betti numbers ($\ell \ne p$), and the base-field cardinality $q = |k|$?
\end{openquestion}

Our proof of Theorem~\ref{thm:fixed-open} is ineffective at two steps. From de Jong's alteration theorem \cite{dJ}, we get no explicit bound on the degree $[k(V') : k(V)]$ or on the cohomology dimensions of $Y$. Likewise, from Kahn's finite generation theorem \cite{Kahn}, we get no explicit bound on the ranks of $\Gamma(W, \mathcal{O}_W^\times)$ and $\Pic(W)$. Even for a surface $\dim V = 2$, where embedded resolution of singularities is effective, we still lack an explicit upper bound on $|T(V)[p]|$.

\begin{openquestion}[Finite valuation test sets on a fixed model]\label{oq:finite-valuations}
For a smooth projective variety $Y$ over a finite field $k$ and a strict normal crossings boundary $D = Y \setminus V$, Example~\ref{ex:sharpness} shows that testing tameness only at the prime divisors of $Y$ does not rule out wildly ramified boundary residues. Is there a finite family of divisorial valuations depending only on $(Y, D)$ and $p$, such as prime divisors together with finitely many monomial valuations along the strata of $D$, whose common tame kernel inside $\Br(V)[p]$ is already finite?
\end{openquestion}

In Lemma~\ref{lem:residue-test}, we had to test all divisorial valuations of $F/k$, since the Hensel rescaling exponent $N$ depends on the standard \'etale chart $A$ that supports $\alpha$. We do not know whether a fixed finite set of valuations on $(Y, D)$ already makes the tame kernel inside $\Br(V)[p]$ finite, or whether an infinite sequence of classes $\alpha \in \Br(V)[p]$ with unbounded wild-ramification slopes along $D$ can miss every finite set of divisorial valuations of $F/k$.

\appendix

\section{Hensel rescaling for standard \'etale charts}\label{app:hensel}

In this appendix, we prove the two Taylor and Hensel rescaling lemmas that we used in Lemma~\ref{lem:residue-test} and Theorem~\ref{thm:main}(ii).

\begin{lemma}[Single-variable Gauss substitution lift]\label{lem:hensel-single}
Let $E$ be a field with a discrete valuation $u$ and uniformizer $\pi \in E$, and let
\[
 A = \bigl(E[t]_{(t)}[X]/(g(t, X))\bigr)_{h(t, X)}
\]
be an integral standard \'etale neighborhood of $(E[t]_{(t)}, (t))$, where $g \in E[t]_{(t)}[X]$ is monic in $X$, $g(0, a) = 0$ for some $a \in E$, $g_X(0, a) \ne 0$, and $h(0, a) \ne 0$. Set $P = \Frac(A)$, let $w$ be the Gauss extension of $u$ to $E(T)$, and put $L = E(T)_w^h$. Then for all sufficiently large integers $N$, there exist two $E$-embeddings $\phi_1, \phi_2 \colon P \hookrightarrow L$ satisfying $\phi_1(t) = \pi^N T$ and $\phi_2(t) = \pi^N T^2$.
\end{lemma}

\begin{proof}
We expand $g$ and $h$ around $X = a$ in the translated variable $Y = X - a$:
\[
 g(t, a + Y) = \sum_{j=0}^m c_j(t) Y^j,
 \qquad
 h(t, a + Y) = \sum_{j=0}^r d_j(t) Y^j,
\]
with $c_j(t), d_j(t) \in E[t]_{(t)}$, $c_0(0) = g(0, a) = 0$, $c_1(0) = g_X(0, a) \ne 0$, and $d_0(0) = h(0, a) \ne 0$. We fix an integer $K_0 \ge 1$ large enough that
\[
 u\bigl(\pi^{(j-1)K_0} c_j(0) / c_1(0)\bigr) > 0 \quad (2 \le j \le m),
 \qquad
 u\bigl(\pi^{jK_0} d_j(0) / d_0(0)\bigr) > 0 \quad (1 \le j \le r).
\]
Then the rescaled limiting polynomials $\pi^{-K_0} c_1(0)^{-1} g(0, a + \pi^{K_0} Z)$ and $d_0(0)^{-1} h(0, a + \pi^{K_0} Z)$ lie in $\mathcal{O}_{E,u}[Z]$ and reduce modulo $\pi$ to $Z$ and $1$.

Let $\mathcal{O}_L$ be the valuation ring of $L$. Under either choice $t_i \in \{\pi^N T, \pi^N T^2\}$, the element $t_i$ is transcendental over $E$ (even when $p = 2$), so every nonzero polynomial in $E[t]$ takes a nonzero value in $L$. Thus for every $N \ge 1$ we obtain an $E$-algebra embedding $E[t]_{(t)} \hookrightarrow L$ that sends $t \mapsto t_i$. Since $w(t_i) = N$, as $N \to \infty$ we see that each of the finitely many coefficients $c_j(t), d_j(t) \in E[t]_{(t)}$ satisfies $w(c_j(t_i) - c_j(0)) \to \infty$ and $w(d_j(t_i) - d_j(0)) \to \infty$ in $L$. For our fixed $K_0$ and all sufficiently large $N$, the rescaled polynomials
\[
 \tilde{g}_i(Z) \coloneqq \pi^{-K_0} c_1(0)^{-1} g(t_i, a + \pi^{K_0} Z),
 \qquad
 \tilde{h}_i(Z) \coloneqq d_0(0)^{-1} h(t_i, a + \pi^{K_0} Z)
\]
lie in $\mathcal{O}_L[Z]$ and reduce modulo $\pi$ to $Z$ and $1$. By Hensel's lemma in $\mathcal{O}_L$, we find a root $Z_i \in \pi \mathcal{O}_L$ of $\tilde{g}_i$. Putting $x_i = a + \pi^{K_0} Z_i \in L$, we have $g(t_i, x_i) = 0$, $w(x_i - a) \ge K_0 + 1$, and $\tilde{h}_i(Z_i) \in 1 + \pi \mathcal{O}_L \subset \mathcal{O}_L^\times$, so $h(t_i, x_i) \ne 0$. We thus obtain $E$-algebra homomorphisms $\phi_i \colon A \to L$ that send $t \mapsto t_i$ and $X \mapsto x_i$. Since $A$ is an integral domain that is algebraic over $E[t]$, every nonzero element of $A$ satisfies a polynomial relation over $E[t]$ whose constant term in $E[t]$ is nonzero. Since both $\pi^N T$ and $\pi^N T^2$ are transcendental over $E$ (even when $p = 2$), no nonzero element of $A$ maps to $0$, whence $\phi_1$ and $\phi_2$ are injective and extend to $E$-embeddings $P \hookrightarrow L$.
\end{proof}

\begin{lemma}[Completion-to-henselization approximation on smooth varieties]\label{lem:hensel-multi}
Let $(K, v)$ be a discretely valued field with henselization $K_v^h$ and completion $\widehat{K}_v$, and let $P$ be a smooth $K$-variety of dimension $g \ge 1$. If $P(\widehat{K}_v)$ is nonempty, then $P(K_v^h)$ is nonempty.
\end{lemma}

\begin{proof}
Pick a point $x_0 \in P(\widehat{K}_v)$. Since $P/K$ is smooth, we pick a Zariski-open affine neighborhood $W \subset P$ of $x_0$ that admits a standard \'etale presentation over $\mathbb{A}^g_K$,
\[
 W \cong \Spec\bigl((K[X_1,\dots,X_g][Y]/(f(X,Y)))_{h(X,Y)}\bigr),
\]
where $f$ is monic in $Y$ and at the coordinates $(c_0, y_0) \in \widehat{K}_v^g \times \widehat{K}_v$ of $x_0$ we have $f(c_0, y_0) = 0$, $f_Y(c_0, y_0) \ne 0$, and $h(c_0, y_0) \ne 0$.

We write $a_j(c, b)$ and $d_j(c, b)$ for the coefficients of $Z^j$ in the Taylor expansions of $f(c, b + Z)$ and $h(c, b + Z)$, so $a_0(c_0, y_0) = 0$ and $a_1(c_0, y_0) d_0(c_0, y_0) \ne 0$. Let $\pi_v$ be a uniformizer of $v$, and fix an integer $m \ge 1$ large enough that at $(c_0, y_0)$ we have
\[
 v\bigl(\pi_v^{(j-1)m} a_j(c_0, y_0) / a_1(c_0, y_0)\bigr) > 0 \quad (j \ge 2),
 \qquad
 v\bigl(\pi_v^{jm} d_j(c_0, y_0) / d_0(c_0, y_0)\bigr) > 0 \quad (j \ge 1).
\]
Since $K_v^h$ is dense in $\widehat{K}_v$ in the $v$-adic topology and these finitely many conditions are open, we pick $(c, b) \in (K_v^h)^g \times K_v^h$ close enough to $(c_0, y_0)$ that $a_1(c, b) d_0(c, b) \ne 0$, all displayed valuation inequalities hold at $(c, b)$, and $v(a_0(c, b)) > m + v(a_1(c, b))$. The rescaled polynomials
\[
 \tilde{f}(Z) \coloneqq \frac{f(c, b + \pi_v^m Z)}{\pi_v^m f_Y(c, b)},
 \qquad
 \tilde{h}(Z) \coloneqq \frac{h(c, b + \pi_v^m Z)}{h(c, b)}
\]
then lie in $\mathcal{O}_{K,v}^h[Z]$ and reduce modulo $\pi_v$ to $Z$ and $1$. Applying Hensel's lemma in $\mathcal{O}_{K,v}^h$, we find $z \in \pi_v \mathcal{O}_{K,v}^h$ with $\tilde{f}(z) = 0$ and $\tilde{h}(z) \in 1 + \pi_v \mathcal{O}_{K,v}^h \subset (\mathcal{O}_{K,v}^h)^\times$. Putting $y = b + \pi_v^m z \in K_v^h$, we have $f(c, y) = 0$ and $h(c, y) \ne 0$, which gives us our point $(c, y) \in W(K_v^h) \subset P(K_v^h)$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}